\documentclass[12pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.02in,top=0.99in,bottom=0.96in,headheight=25pt,headsep=16pt,footskip=30pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype,booktabs,enumitem}
\usepackage{xcolor,tikz}
\usetikzlibrary{arrows.meta}
\usepackage{fancyhdr,titlesec}
\usepackage{embedfile}
\usepackage{hyperref}
\definecolor{ink}{HTML}{172F44}
\definecolor{accent}{HTML}{006865}
\definecolor{pale}{HTML}{E6F3F2}
\definecolor{amber}{HTML}{994514}
\definecolor{apricot}{HTML}{FBEFE5}
\definecolor{muted}{HTML}{536877}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\file}[1]{\texttt{#1}}
\newcommand{\word}[1]{\texttt{#1}}
\newcommand{\ct}[1]{\psi(#1)}
\newcommand{\arxivlink}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\cvec}[1]{(#1)^{\mathsf T}}

\begin{document}

\title{An infinite path in five dimensions with no three collinear points}

\author{Jeffrey Shallit\\
School of Computer Science\\
University of Waterloo\\
Waterloo, ON  N2L 3G1 \\
Canada\\
\href{mailto:shallit@uwaterloo.ca}{\tt shallit@uwaterloo.ca}}

\maketitle

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\begin{abstract}
Start at the origin and, at each step, increase one coordinate by one.
Can we walk forever without visiting $3$ points on a straight line?
It is known that
$9$ steps force a collinear triple in $\N^3$.  A construction was
previously known for $\N^6$.
We give an
explicit construction in $\N^5$ using a rather
large iterated morphism on five letters.
\end{abstract}

\section{Introduction}\label{sec:intro}
Write $\N=\{0,1,2,\ldots\}$. In dimension $d$, a point of $\R^d$ is
a list of $d$ real numbers called its coordinates. The points whose
coordinates belong to $\N$ form $\N^d$. A vector describes a change
in the coordinates. Adding the \emph{unit vector} $e_j$ increases
coordinate $j$ by one and leaves the others unchanged.

A \emph{path} here is a sequence $P_0,P_1,\ldots$ starting at the origin
$P_0=0$ in which each step adds one of the unit vectors $e_1,\ldots,e_d$.
We call the points $P_i$ the \emph{vertices} of this
path. Each step increases the coordinate sum by one, so $P_i$ has
coordinate sum $i$ and no two vertices coincide. Points are
\emph{collinear} if they lie on a single straight line in $\R^d$.

\begin{theorem}\label{thm:main}
There is an infinite path of this kind in $\N^5$ with no $3$
collinear vertices.
\end{theorem}

\subsection{Previous work}
In 1971 Brown~\cite{brown} asked about paths in the {\it plane\/}
using steps north
and east. Montgomery~\cite{mont} showed that for every prescribed
finite number
of points, a sufficiently long such path visits that many on one line.
In 1979 Gerver and Ramsey~\cite{gr} gave an explicit bound for the plane.  
They also proved that
in $3$ dimensions, $9$ steps chosen from the three unit vectors
$\{(1,0,0),(0,1,0),(0,0,1)\}$
already force a collinear triple.

The choice of steps matters. In 2026 Cambie and Kalviainen~\cite{ck}
avoided collinear triples indefinitely in $3$ dimensions by allowing
$16$ different steps. Their construction immediately
gave an infinite path in dimensions $16$ \cite{shallit}.
Cambie, Kalviainen and
Shallit~\cite{cks} then gave one in dimension $6$.
Here we give such a path in dimension $5$.  The true minimum
dimension is therefore either $4$ or $5$.

\subsection{The idea of the proof}
Start with one step.  Use a morphism on $5$ letters, one
for each dimension, to replace that step with a list of
steps; then iterate it.

We locate a point by
recording its position inside a replacement, then the position of that
replacement inside the next larger one, and so on. For three points
we ask where these records first disagree. A finite check on the five replacement sequences then rules out collinearity.

\section{Reading a path as a word}\label{sec:word}
\subsection{Counting the steps}
A \emph{word} is a finite or infinite sequence of letters. We write $uv$
for $u$ followed by $v$, when $u$ is finite. Our five letters
are $0,1,2,3,4$. Letter $a$ means the step $e_{a+1}$. For instance,
the word \word{040} instructs us to increase coordinate one, then
coordinate five, then coordinate one again.

Write $|u|$ for the length of a finite word $u$ and $\ct{u}$ for the
Parikh vector of letter counts in the order $0,1,2,3,4$. We regard vectors
as columns. The superscript $\mathsf T$ turns a row into a column.
Thus $\ct{\word{040}}=\cvec{2,0,0,0,1}$. A \emph{prefix} is an initial
portion of a word, possibly empty. The vertex reached after $i$ steps
is the count vector of the prefix of length $i$.

\begin{lemma}\label{lem:freq}
Suppose $u$ and $v$ are two consecutive nonempty portions of a word.
The vertices of its path at the start of $u$, between $u$ and $v$,
and at the end of $v$ are collinear exactly when
\[
                         \frac{\ct{u}}{|u|}=\frac{\ct{v}}{|v|}.
\]
\end{lemma}
\begin{proof}
The two successive changes in position are $\ct{u}$ and $\ct{v}$.
The three points are collinear exactly when the changes are
\emph{proportional}, meaning that multiplying one by a single number
gives the other. Summing the coordinates shows that this number
must be the ratio of the two lengths. This gives the stated equality.
\end{proof}

\subsection{Why different lengths matter}
The fraction of positions occupied by a letter is its \emph{frequency}.
If $|u|=|v|$, equal frequencies mean that $v$ is a rearrangement of
$u$. The pair $uv$ is then called an \emph{abelian square}.
In a celebrated paper,
Ker\"anen~\cite{keranen} constructed an infinite word on four letters
avoiding abelian squares; this is the minimum possible alphabet size for
the problem.  

In this paper, though, we must also exclude equal frequencies
across portions of {\it different\/} lengths.

\begin{center}
\begin{tikzpicture}[x=0.91cm,y=1cm,>=Stealth]
  \draw[muted,thin] (-0.45,0)--(12.45,0);
  \draw[accent,line width=1.6pt] (0,0)--(4,0);
  \draw[amber,line width=1.6pt] (4,0)--(12,0);
  \foreach \x in {0,4,12}{
    \fill[ink] (\x,0) circle(2.5pt);
    \node[below=2pt,ink] at (\x,0) {$P_{\x}$};
  }
  \node[above=3pt,accent] at (2,0) {\texttt{0123}};
  \node[above=3pt,amber] at (8,0) {\texttt{21013032}};
\end{tikzpicture}
\end{center}
In this example each of $0,1,2,3$ occurs once in the
first portion and twice in the second. Hence $P_{12}=3P_4$ when
$P_0=0$. The diagram shows the line through these three points.
The path itself leaves that line between visits.
It is easy to verify that
the twelve letters above contain no abelian square. 

\section{Five words that specify an infinite path}\label{sec:sub}
\subsection{The replacement rule}

A \emph{substitution},
also called a \emph{morphism}, assigns a nonempty finite word $h(a)$
to each letter $a$. It acts on a word by replacing each letter and
joining the results in their original order. Thus $h(\word{04})$
is $h(0)h(4)$. We call each replacement word a \emph{block}.

The five lines of the file \file{morphism.txt}, in order, specify
the values of $h(0), h(1), h(2), h(3),$ and $h(4)$.
This file is part of the construction. It is embedded in both
the PDF and the \LaTeX{} source. Section~\ref{sec:run} explains how
to extract it. The table shows the two ends of each block.
Section~\ref{sec:discovery} explains how the five words were found.
\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
Letter & Block length & First twelve letters & Last five letters\\
$a$ & & of $h(a)$ & of $h(a)$ \\
\midrule
$0$ & $44\,899$ & \word{042401404301} & \word{21323}\\
$1$ & $44\,899$ & \word{042404321314} & \word{21323}\\
$2$ & $44\,138$ & \word{042401404303} & \word{21323}\\
$3$ & $38\,050$ & \word{042404321314} & \word{21323}\\
$4$ & $44\,899$ & \word{042404321314} & \word{21323}\\
\bottomrule
\end{tabular}
\end{center}

Write $h^n$ for $n$ applications of $h$, with $h^0$ leaving each word
unchanged. An infinite word $W$ is a \emph{fixed point} of $h$ if $h(W)=W$.

\begin{proposition}\label{prop:fixed}
The words $0,h(0),h^2(0),\ldots$ are longer and longer prefixes of
one infinite word $W$, which is a fixed point of $h$.
\end{proposition}
\begin{proof}
Since $h(0)$ starts with $0$, write $h(0)=0s$ for a nonempty word
$s$. Thus $h^{n+1}(0)=h^n(0)h^n(s)$. Each word extends its predecessor.
Their lengths grow without bound, so these prefixes determine $W$.
The word $h(W)$ begins with $h^{n+1}(0)$ for every $n$, giving $h(W)=W$.
\end{proof}

\subsection{The displacement of a whole block}
Place the five count vectors side by side to form a matrix $M$, with column $a+1$ equal to $\ct{h(a)}$.
Counting the letters in the five blocks gives
\begin{equation}\label{eq:M}
 M=pA,\qquad p=761,\qquad
 A=\begin{pmatrix}
 20&6&8&8&17\\17&17&6&7&9\\9&16&19&7&9\\
 7&10&16&15&6\\6&10&9&13&18
 \end{pmatrix}.
\end{equation}
For example, $h(0)$ has $20\cdot761=15\,220$ copies of the letter
$0$. Each occurrence of $a$ in $u$ contributes column $a+1$ to
the total for $h(u)$.
Consequently $\ct{h(u)}=M\ct{u}$ for every finite word $u$.

\section{Locating a point inside a block}\label{sec:digits}
\subsection{Measuring from a boundary}
A \emph{cut} is a position between letters or at either end of a word.
Suppose a cut divides a block into $uv$. We measure from whichever
end is nearer in steps, choosing the start in a tie. The resulting
vector, called the \emph{signed offset} of the cut, is
\[
 r=\begin{cases}
       \ct{u}, & \text{if } |u|\le |v|;\\
       -\ct{v}, & \text{if } |u|>|v|.
    \end{cases}
\]
Let $R$ be the set of all signed offsets in the five blocks, counting
each vector once. In particular $0\in R$ because a block boundary
has offset zero.

\begin{center}
\begin{tikzpicture}[x=0.96cm,y=0.94cm,>=Stealth]
\fill[pale] (0,0) rectangle (2,0.74);
\fill[apricot] (11,0) rectangle (12,0.74);
\draw[muted,line width=0.55pt] (0,0) rectangle (12,0.74);
\foreach \x in {1,2,3,4,7,8,9,10,11}
  \draw[muted,line width=0.4pt] (\x,0)--(\x,0.74);
\foreach \x/\a in {0/0,1/4,2/2,3/4,7/2,8/1,9/3,10/2,11/3}
  \node[ink] at (\x+0.5,0.37) {\texttt{\a}};
\node[muted] at (5.5,0.37) {$\cdots$};
\foreach \x in {0,2} \draw[accent,line width=1.1pt] (\x,-0.06)--(\x,0.85);
\foreach \x in {11,12} \draw[amber,line width=1.1pt] (\x,-0.06)--(\x,0.85);
\draw[->,accent,line width=1pt] (0,0.99)--(2,0.99) node[midway,above=1pt] {$e_1+e_5$};
\draw[->,amber,line width=1pt] (12,0.99)--(11,0.99) node[midway,above=1pt] {$-e_4$};
\end{tikzpicture}
\end{center}
The picture shows $h(0)$. The cut after \word{04} has offset $e_1+e_5$.
One step before the end, the offset is $-e_4$, since letter $3$ adds
$e_4$. All five blocks share this last step. Measuring from the end
represents the five positions by exactly the same vector.

Why is that helpful? Measured from their starts, those five positions
would instead be $Me_{a+1}-e_4$ for $0\le a\le4$. They differ, but all
their differences are divisible by $761$ in every coordinate.
An arithmetic test using remainders after division by $761$ could
never tell them apart.

\begin{lemma}\label{lem:boundary}
Let $u$ be a finite word. Every vertex $X$ of the path described by
$h(u)$ has the form $X=r+MP$, where $r\in R$ and $P$ is a vertex
of the path described by $u$.
\end{lemma}
\begin{proof}
The chosen block boundary comes after the substitution of a prefix
$v$ of $u$. That boundary is at $\ct{h(v)}=M\ct{v}$. Set $P=\ct{v}$
and add the signed offset. At either endpoint take $r=0$.
\end{proof}

\subsection{An example with two blocks}
Since $h(0)$ begins with \word{04}, the first two blocks in $h^2(0)$
are $h(0)$ and $h(4)$. Their common boundary is $Me_1$.
One step before it and two steps after it we reach, respectively,
\[
                -e_4+Me_1\qquad\text{and}\qquad (e_1+e_5)+Me_1.
\]
Both descriptions use the same boundary. Only the offset changes.
This is the first instance of the expansion we use below.

\section{Expansions with vector digits}\label{sec:sums}
\subsection{A larger set of points}

In the decimal expansion $407=7+10\cdot0+10^2\cdot4$, the units
digit can be removed by subtracting $7$ and dividing by $10$.
Our expansions use the matrix $M$ in place of $10$ and vectors
from $R$ in place of the digits $0,\ldots,9$.

Let $\Z$ denote the integers. Allowing all finite lists of digits gives the set
\begin{equation}\label{eq:set}
 \mathcal S=\left\{r_0+Mr_1+\cdots+M^n r_n\ :\ n\ge0,\quad
                         r_0,\ldots,r_n\in R\right\}.
\end{equation}
Here $n$ is any nonnegative integer. The power $M^j$ acts by
multiplying by $M$ a total of $j$ times. The \emph{identity matrix}
$M^0$ leaves every vector unchanged. Call $r_j$ the \emph{digit at index $j$} of this
expansion and $r_0$ its \emph{first digit}. The first digit plays the role
of the units digit, regardless of how large $n$ is.

\begin{proposition}\label{prop:contain}
Every vertex of the path described by the infinite word $W$ belongs
to $\mathcal S$.
\end{proposition}
\begin{proof}
The path of the single letter $0$ has vertices $0$ and $e_1$. Both
are digits in $R$, since $h(0)$ begins with $0$. If a vertex $P$ has
the expansion $P=r_0+Mr_1+\cdots+M^nr_n$, then
\[
 r+MP=r+Mr_0+M^2r_1+\cdots+M^{n+1}r_n
\]
is another expansion whenever $r\in R$. Lemma~\ref{lem:boundary}
therefore gives the assertion successively for the paths of
$0,h(0),h^2(0),\ldots$. Every finite prefix of $W$ occurs at the
start of one of these words by Proposition~\ref{prop:fixed}.
\end{proof}

We have deliberately allowed all digit choices. For example,
$-e_4\in\mathcal S$ although the path never leaves $\N^5$. The gain
is that deleting the first digit always leaves another point in
$\mathcal S$. We need never decide which lists of digits actually
describe points of the path.

\subsection{What could a collinear triple look like?}
Imagine deleting common first digits from three expansions until
they first disagree. If three different digits appear, we will use
a test on $R$ alone. The more delicate case occurs when two of the
three expansions still agree. Here is an example with $a,b,c,d,e,f,g$
standing for digits in $R$, where $b\ne f$ and $d\ne e$.
\[
 \begin{array}{c|cccc}
 \text{Index}&0&1&2&3\\ \hline
 X&{\color{muted}a}&{\color{accent}b}&c&d\\
 Y&{\color{muted}a}&{\color{accent}b}&c&e\\
 Z&{\color{muted}a}&{\color{amber}f}&g&0
 \end{array}
\]
After we delete $a$, the expansions of $X$ and $Y$ still agree in
two places. Subtracting those shortened expansions gives $M^2(d-e)$.
The shortened $Z$ minus the shortened $Y$ gives $f-b+M(g-c)-M^2e$.
We need to show that these two differences cannot be proportional.

\section{Two ways to read the first digit}\label{sec:arith}
\subsection{What remains after division}

For integers $a,b$ and a positive integer $m$, write $a\equiv b\pmod m$
if $m$ divides $a-b$. 
For vectors and matrices we do this entry by entry. Write $v_i$ for coordinate $i$ of a vector $v$.
It is easy to verify that $p=761$ is prime.
Write $\F_p$ for the field of remainders modulo $p$. 

For $X\in\mathcal S$, write $X=r+MP$ with first digit $r$ and the
remaining expansion $P$, using $P=0$ if necessary. Since $M=pA$,
\[
                         X\equiv r\pmod p.
\]
If two points $X,Y$ start with the same digit $r$, write
$Y=r+MQ$. Their difference is $pA(P-Q)$. The factor $p$ alone
tells us little about the line through them. For example, $e_1$
and $pe_1$ point in the same direction.

Dividing $X-Y$ by $p$ leaves a factor $A$. We seek a matrix $C$
for which $CA$ vanishes modulo $p^2$, while $C$ can still
distinguish different first digits.

\subsection{One identity with two consequences}

Let $I$ be the five-by-five identity matrix. Define
\[
 C=A^4-89A^3+2302A^2-30635A+194742I.
\]
Multiplying out using~\eqref{eq:M} gives
\begin{equation}\label{eq:CA}
                       CA=p^2I.
\end{equation}
Thus $A$ has
an inverse $A^{-1}=C/p^2$ over the reals and $M$ has inverse
$M^{-1}=C/p^3$. Since $CM=p^3I$, we have
\[
                        CX\equiv Cr\pmod{p^2}.
\]
The polynomial formula has a second use. When two expansions
agree for $k$ digits, their difference has a factor $A^k$.
The following lemma lets us handle all $k$ with just one test.

\begin{lemma}\label{lem:stable}
For $v\in\Z^5$, if $Av\not\equiv0\pmod p$, then
$A^kv\not\equiv0\pmod p$ for every integer $k\ge1$.
\end{lemma}
\begin{proof}
Suppose $k\ge2$ is the first failure. Put $w=A^{k-1}v$. Then
$w\not\equiv0$ and $Aw\equiv0$ modulo $p$. Every term in $Cw$
containing $A$ vanishes modulo $p$, leaving
$Cw\equiv194742w\equiv687w\not\equiv0$. On the other hand,
$Cw=CA\,A^{k-2}v=p^2A^{k-2}v$ by~\eqref{eq:CA}. This is a contradiction.
\end{proof}

\section{The finite calculation}\label{sec:check}
In $\F_p^5$, a line consists of the points
$x+tv$ as $t$ runs through $\F_p$, with $v\ne0$. As over the reals,
three distinct points lie on one line precisely when the differences
from one of them to the other two are proportional.

\begin{proposition}\label{prop:cert}
The set $R$ contains $216\,497$ digits and satisfies three conditions.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The map $r\mapsto Ar\bmod p$ is injective on $R$.
\item The map $r\mapsto Cr\bmod p^2$ is injective on $R$.
\item No three distinct points of $R$ reduced modulo $p$ are collinear
in $\F_p^5$.
\end{enumerate}
\end{proposition}

\subsection{Checking triples by comparing pairs}

Given different points $x,y$ in $\F_p^5$, divide $x-y$ by its first
nonzero coordinate. Write $D(x,y)$ for this vector. The division
removes the scale of $x-y$ while retaining the direction of the line.

\begin{lemma}\label{lem:directions}
For distinct $x_1,\ldots,x_N\in\F_p^5$, it suffices to check that
for each fixed $i$ the vectors $D(x_i,x_j)$ with $j<i$ are all
different. This test succeeds exactly when no three points are collinear.
\end{lemma}
\begin{proof}
Two nonzero vectors give the same result after division precisely
when they are proportional. A repetition therefore
gives a collinear triple. Conversely, any such triple gives a repetition
at the point with largest index.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:cert} by exhaustive computation]
The supplied program \file{check5.cpp} first verifies the matrix identity,
the allowed letters, the starting letter and the five count vectors. It forms
the signed offsets at all $216\,885$ cuts, omitting each final cut
because it repeats zero. Removing repetitions of integer vectors leaves
$216\,497$ offsets. Their images under the maps in (i) and (ii)
each form a set of that same size.

By (i) the digits remain distinct modulo $p$, since equal reductions
would give equal images under $A$. For these reduced points the program
computes all $\binom{216497}{2}=23\,435\,367\,256$ directions of
Lemma~\ref{lem:directions}. There is no repetition for any fixed $i$,
which proves (iii).
\end{proof}

\subsection{Why use the square of the prime?}
Take the cuts twelve steps before the ends of $h(2)$ and $h(1)$.
The remaining letters are \word{204210321323} and \word{430204021323}.
Their signed offsets $r,s$ satisfy
\[
 r-s=\cvec{1,-1,-1,0,1},\quad
 C(r-s)=761\,\cvec{-5,-90,-10,47,65}.
\]
Thus $Cr$ and $Cs$ agree modulo $761$ but differ modulo $761^2$.
The extra precision in condition (ii) distinguishes these actual cuts.

\section{The first disagreement}\label{sec:proof}
We can now prove a statement about all the expansions in
\eqref{eq:set}. The key is to keep track of how many digits two
points share before they disagree.

\begin{theorem}\label{thm:all}
No three distinct points of $\mathcal S$ lie on a line in $\R^5$.
\end{theorem}
\begin{proof}
Suppose three distinct points of $\mathcal S$ are collinear. Choose
one expansion for each point and append zero digits to make their
lengths equal. If all first digits are $r$, apply the same operation
to all three points using the formula
\[
                    X\longmapsto M^{-1}(X-r).
\]
This deletes the first digit. The operation is reversible and sends a line
$a+tb$ to the line $M^{-1}(a-r)+tM^{-1}b$, where $t$ ranges over
the real numbers and $b\ne0$. Repeat until the first digits are not all the same. This must happen,
since identical expansions would give identical points. Call the
resulting points $X,Y,Z$.

\bigskip\noindent
\emph{Three different first digits.}
Modulo $p$, the three points reduce to their first digits. These
remain distinct by Proposition~\ref{prop:cert}(i). To see why they
remain collinear, put $d=X-Y$ and $f=Z-Y$. Proportionality over
the reals gives $d_i f_j=f_i d_j$ for every $i,j$. These integer
equalities hold modulo $p$ as well. Choose $i$ with $d_i\not\equiv0$.
Then $f=(f_i/d_i)d$ in $\F_p^5$, contradicting
Proposition~\ref{prop:cert}(iii).

\bigskip\noindent
\emph{Exactly two equal first digits.}
Let $X,Y$ be the pair that agree, and let $k\ge1$ be the first index
where their digits $r_k,s_k$ differ. Canceling the earlier terms gives
\[
 u=\frac{X-Y}{p^k}=A^k(r_k-s_k+Mt),\qquad v=Z-Y,
\]
where $t$ is the difference of the remaining expansions after
index $k$. Indeed, the first surviving term of $X-Y$ is
$M^k(r_k-s_k)$, and $M^k=p^k A^k$. In particular $u$
has integer coordinates.

Proposition~\ref{prop:cert}(i) gives $A(r_k-s_k)\not\equiv0\pmod p$.
Since $M\equiv0\pmod p$, Lemma~\ref{lem:stable} now gives
\[
               u\equiv A^k(r_k-s_k)\not\equiv0\pmod p .
\]
The factor $A$ in $u$ gives $Cu\equiv0\pmod{p^2}$ by~\eqref{eq:CA}.
Yet $Cv\not\equiv0\pmod{p^2}$ because $Z,Y$ have different first
digits and Proposition~\ref{prop:cert}(ii) separates them.

Choose a coordinate $u_i$ that is not divisible by $p$. If $X,Y,Z$
are collinear, dividing $X-Y$ by $p^k$ leaves it proportional to
$Z-Y$. Thus $u_i v=v_i u$. Applying $C$ gives
\[
                         u_i Cv=v_i Cu.
\]
Modulo $p^2$ the right side is zero. The left side is nonzero because
$u_i$ has an inverse modulo $p^2$. This is the required contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Read $W$ as a path starting at zero. Every step is a positive unit
step. Proposition~\ref{prop:contain} places every vertex in
$\mathcal S$, so Theorem~\ref{thm:all} gives the result.
\end{proof}

\section{How the construction was found}\label{sec:discovery}

In this section we give a route to the empirical discovery
of the  particular construction we used.
This is not part of the proof.

Where did $761$ come from? Imagine erasing the numbers in
\eqref{eq:M} and keeping the proof. We can use the proof to decide
what to look for. We first seek a matrix that tells us how many of
each letter to use. Only then do we try to put the letters in order.

\subsection{Working backwards from a pair of equal digits}

For now let $p$ be an unknown prime and $A$ a five-by-five matrix of
positive integers. Taking $M=pA$ makes every complete block disappear
modulo $p$. This leaves the first digit visible. When two first digits
agree, Section~\ref{sec:proof} gives us something else to exploit.
After dividing the difference of the two points by the appropriate
power of $p$, we still have a vector of the form $Aw$ with $w\in\Z^5$.

Suppose we could assign a number to each vector by multiplying
it by a row $z$ of five integers and taking a remainder. We want
every $Aw$ to give zero, and different digits to give different
numbers. Then a difference between unlike digits could never give
zero. How many numbers will we need?

Let $s_j$ be the sum of column $j+1$ of $A$, so the length of $h(j)$
is $L=ps_j$. Its $L$ cuts before letters all have different signed
offsets. Indeed, the sum of the coordinates at cut $i$, for $0\le i<L$,
is either $i$ or $i-L$, and so determines $i$ modulo $L$. Even one
block therefore needs more than $p$ numbers. The next power of $p$
suggests the following test, in which we call $\ell(r)$ the
\emph{label} of $r$.
\[
             \ell(r)=zr\bmod p^2,\qquad zA\equiv0\pmod{p^2}.
\]
At least one entry of $z$ must be nonzero modulo $p$, since otherwise
only the $p$ multiples of $p$ would be available as labels.

\subsection{Why look for a determinant equal to a prime square?}

Recall that the cofactor of entry $(i,j)$
is $(-1)^{i+j}$ times the determinant left after deleting row $i$
and column $j$. One can equally well use any row for this calculation.
Also
recall that putting the cofactors of column $i$ in row $i$ for each $i$ gives
a matrix $B$ called the \emph{adjugate} of $A$.

\begin{lemma}\label{lem:search}
If $zA\equiv0\pmod{p^2}$ and some entry of $z$ is nonzero modulo $p$,
then $p^2$ divides $\det A$. Conversely, if $p^2$ divides $\det A$,
every row $z$ of $B$ satisfies $zA\equiv0\pmod{p^2}$.
\end{lemma}
\begin{proof}
Expanding a determinant down a column gives $BA=(\det A)I$.
Indeed, entry $(i,j)$ is the determinant obtained by replacing
column $i$ of $A$ by column $j$. It is zero for $i\ne j$ because
two columns then agree. Expanding along rows gives $AB=(\det A)I$.
Thus $0\equiv zAB=(\det A)z\pmod{p^2}$. The stated entry of $z$ is
invertible modulo $p^2$, proving divisibility. The converse follows
from the formula for $BA$.
\end{proof}

\subsection{Choosing the columns and finding the prime}

The simplest nonzero possibilities in Lemma~\ref{lem:search} are
$\det A=\pm p^2$. This gives a convenient search procedure. Draw
five columns, compute the determinant, and see whether its absolute
value is the square of a prime. The prime comes out of the calculation.

How should we choose the columns? If a block has $m$ letters other
than $0$, there are just $m+1$ places between or around them to put
zeros without putting two together. Two successive zeros already give
three collinear points. We would like fairly even letter counts to
leave many choices at each step. Yet if every letter occurred equally
often in each block, the columns would be proportional and the
determinant would be zero.

The successful search used two relatively large entries in each
column. For each integer $s$ from $18$ to $60$, take all lists of
positive integers $a\ge b\ge c\ge d\ge e$ of sum $s$ satisfying
\[
 \lfloor 0.29s\rfloor\le a\le\lfloor 0.34s\rfloor,\qquad
 b\ge\lfloor 0.27s\rfloor,\qquad 10e\ge s .
\]
where $\lfloor \, \cdot \, \rfloor$ is the greatest integer function.
These experimental bounds give $1369$ lists. In each of $18$ million
trials the program drew five lists at random, allowing repetitions.
It alternated between shuffling each list and using a fixed pattern.
In the fixed pattern, shift the list for $h(j)$ down $j$ places, moving
entries past the bottom back to the top. This puts a largest entry
on the diagonal in each column.

\begin{center}
\begin{tabular}{@{}ccrcr@{}}
\toprule
Block & List drawn & Shift & Column, read downwards & $s_j$\\
\midrule
$h(0)$ & $(20,17,9,7,6)$ & $0$ & $(20,17,9,7,6)$ & $59$\\
$h(1)$ & $(17,16,10,10,6)$ & $1$ & $(6,17,16,10,10)$ & $59$\\
$h(2)$ & $(19,16,9,8,6)$ & $2$ & $(8,6,19,16,9)$ & $58$\\
$h(3)$ & $(15,13,8,7,7)$ & $3$ & $(8,7,7,15,13)$ & $50$\\
$h(4)$ & $(18,17,9,9,6)$ & $4$ & $(17,9,9,6,18)$ & $59$\\
\bottomrule
\end{tabular}
\end{center}
These five lists, drawn on trial $3\,859\,709$, give exactly the
matrix in~\eqref{eq:M}. The search considered primes between $160$
and $1\,100$. For each prime it kept track of the smallest sum
$S=s_0+\cdots+s_4$ seen among the matrices that passed its tests.

Why minimize $S$? There are $pS$ cuts before letters and just $p^2$
possible labels. If all those cuts needed different labels, they would
use a fraction $S/p$ of the available supply. In our case there are
$761\cdot285=216\,885$ cuts and $579\,121$ labels. Sharing offsets
brings the actual number needed down to $216\,497$.

Allowing the column sums to vary was essential even to get this far.

\begin{lemma}
If $|\det A|=p^2$ and $1<s_j<p$ for all $j$, the five blocks
cannot all have the same length.
\end{lemma}
\begin{proof}
If all column sums equal $s$, add the other four rows of $A$ to
its first row. The determinant is unchanged, and every entry in the
first row is now $s$. Hence $s$ divides $p^2$, impossible since
$1<s<p$.
\end{proof}

\subsection{A small experiment that recovers 761}

Cover the last row of the preceding table. Keep the first four
columns of $A$ fixed. What fifth column $y$ could we use?
Expanding down that column gives $\det A=zy$, where
\[
              z=(9695,-17006,13652,-35166,36416).
\]
These five cofactors depend only on the four columns we kept.

Shift each of the $1\,369$ lists down four places to get
$y=\cvec{b,c,d,e,a}$. Just two choices give a prime square for $|zy|$.
\begin{center}
\begin{tabular}{@{}crcc@{}}
\toprule
$y^{\mathsf T}$ & $zy$ & $S$ & $S/p$\\
\midrule
$(11,11,5,5,12)$ & $249\,001=499^2$ & $270$ & $54.1\%$\\
$(17,9,9,6,18)$  & $579\,121=761^2$ & $285$ & $37.5\%$\\
\bottomrule
\end{tabular}
\end{center}
Choosing $761$ costs us longer words and leaves more labels free.
This small experiment helps explain the attraction of that tradeoff.
In the original search all five columns varied together.

We required each cofactor and the diagonal cofactor sum to be nonzero
modulo $p$. We also kept the entries of $z$ distinct up to sign modulo
$p$, so the ten offsets $\pm e_i$ would have different labels.

We compared the matrices from three runs with different bounds.
We favored short blocks, small values of $S/p$ and fairly even
letter counts. The matrix for $677$ ranked first and the one for
$761$ came second. In preliminary trials using only some of the
direction tests, the search with $677$ stalled on its second block.
With $761$ we filled all five. That success encouraged us to try the
full set of tests with $761$. Certainly, other primes may work too.

\subsection{From the cofactors to the tests in the proof}
The coefficients in Section~\ref{sec:arith} come from an expansion
in a variable $t$.
\[
 \det(tI-A)=t^5-89t^4+2302t^3-30635t^2+194742t-579121.
\]
Add $579121$, divide by $t$ and substitute $A$ for $t$, replacing
the constant $194742$ by $194742I$. This gives $C$. The constant
is the diagonal cofactor sum, nonzero modulo $p$ as needed in
Lemma~\ref{lem:stable}.

\begin{lemma}\label{lem:single}
For the matrix in~\eqref{eq:M}, $\ell(r)=\ell(s)$ exactly when
$Cr\equiv Cs\pmod{p^2}$.
\end{lemma}
\begin{proof}
Since $BA=CA=p^2I$ and $A$ has an inverse, $B=C$. Thus $z$ is
the last row of $C$. For $v=C(r-s)$, equal labels mean
$v_5\equiv0\pmod{p^2}$. Also $Av\equiv0\pmod{p^2}$. The first four
equations now involve only $v_1,\ldots,v_4$. Their coefficient matrix
has determinant $36\,416$, the last entry of $z$. This is invertible
modulo $p^2$, so multiplication by the adjugate gives
$v\equiv0\pmod{p^2}$. The converse follows by taking the last coordinate.
\end{proof}

\subsection{Building the five words from both ends}

The matrix gives the counts. How do we put the letters in order?
We worked on $h(0),h(2),h(4),h(1),h(3)$ in that order, starting with
the blocks whose letter counts looked hardest to meet. We used a
single set of offsets for all five blocks.

We chose short beginnings and endings together so the blocks could
share offsets. All five begin with \word{04240} and end with
\word{21323}. When restarting a search we sometimes borrowed longer
ends from a completed block. For instance, $h(3)$ and $h(1)$ agree
for $121$ letters at each end.

Write an unfinished $h(j)$ as a prefix $u$, a gap and a final word $v$.
The counts still needed are $pAe_{j+1}-\ct{u}-\ct{v}$.
For a letter $a$ still needed, try $ua$ on the left or $av$ on the
right. The cut thus exposed has vector $\ct{u}+e_{a+1}$ or
$-\ct{v}-e_{a+1}$, respectively. Either boundary works for the modular
tests because the two measurements differ by $pAe_{j+1}$, which
vanishes modulo $p$ and has label zero. Filling the last space adds
a step between two cuts already recorded.

For each new offset $r$, check that $Ar\bmod p$ and $\ell(r)$ are
both unused. Then look from $r$ towards the other offsets modulo $p$.
Two equal directions rule out the move by Lemma~\ref{lem:directions}.
Our program tried quick tests on nearby cuts first and checked longer
lists in batches. It favored an end with only one choice and letters
falling behind their required counts, varying the order at random.
When stuck, it used backtracking. 

\subsection{A forced letter in the last block}

At one stage $h(3)$ had $18\,801$ letters at each end. Subtracting
their counts from $761\,\cvec{8,7,7,15,13}$ left
$\cvec{63,57,55,144,129}$ for a gap of $448$ letters.
The first five letters of the completed gap are \word{04201}. What must
come next? The prefix of length $18\,806$ has count vector
$r=\cvec{2984,2660,2586,5640,4936}$ and label $411\,128$.
To try $0$, add the first entry of $z$, giving $411\,128+9695=420\,823$.
The other four entries give the four remaining possibilities.
\begin{center}
\begin{tabular}{@{}crl@{}}
\toprule
Next letter $a$ & $\ell(r+e_{a+1})$ & Earlier cut with this label\\
\midrule
$0$ & $420\,823$ & None\\
$1$ & $394\,122$ & After $17\,053$ letters of $h(2)$\\
$2$ & $424\,780$ & After $39\,172$ letters of $h(4)$\\
$3$ & $375\,962$ & After $33\,432$ letters of $h(0)$\\
$4$ & $447\,544$ & After $5\,417$ letters of $h(0)$\\
\bottomrule
\end{tabular}
\end{center}
Each proposed offset has coordinate sum $18\,807$. None of the four
earlier offsets has this sum, so reusing its label would violate
Proposition~\ref{prop:cert}(ii) by Lemma~\ref{lem:single}. Only $0$ survives.

Even with such help, the successful attempt to fill the $448$ spaces
took $722\,973$ letter placements, counting moves later undone.
The verifier in Section~\ref{sec:check} starts afresh with the five completed words.

\section{Reproducing the calculation}\label{sec:run}
\subsection{Files and commands}
The PDF contains the five blocks in \file{morphism.txt} and their
verifier in \file{check5.cpp}. Both files also appear at the end of
\file{fivepath.tex}. Compiling that source twice with
pdf\LaTeX{} in an empty directory writes the files and resolves the
references. Run the verifier separately with a C++17 compiler.
\begin{verbatim}
g++ -std=c++17 -O3 -fopenmp check5.cpp -o check5
./check5 morphism.txt
\end{verbatim}
Omit \file{-fopenmp} to run on one processor. After the five block
lengths the program reports
\begin{verbatim}
distinct signed offsets 216497
directions checked 23435367256
PASS
\end{verbatim}

\subsection{Why the comparisons are exact}
Each coordinate of $D(x,y)$ is between $0$ and $760$, so it fits in
ten binary digits. The program packs all five coordinates into a
single 64-bit integer. For each $i$ in Lemma~\ref{lem:directions} it
starts a fresh table. If two integers are assigned the same position,
the program compares them in full and moves to the next position if
they differ. Only equality of the full integers counts as a repetition.

\section*{Declaration of AI usage}

Most of this paper was written by GPT 6.3 Astra.  The author checked
the arguments and takes full responsibility for them.

\embedfile[desc={The five substitution words in alphabet order}]{morphism.txt}
\embedfile[desc={C++17 verifier for the calculation}]{check5.cpp}
\end{document}